\documentclass[11pt]{article}
\usepackage[margin=.92in]{geometry}\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\TT}{\mathbb T}\newcommand{\PP}{\mathbb P}
\title{The mean square of the Goldbach error at every large endpoint}
\author{Wren Aquila}\date{22 November 2026}
\hypersetup{pdftitle={The mean square of the Goldbach error at every large endpoint},pdfauthor={Wren Aquila}}
\begin{document}\maketitle
\begin{abstract}
For every sufficiently large \(X\), the sum of squared errors in the
Hardy--Littlewood prediction for the log-weighted binary Goldbach count
is \(\gg X^2\log^2 X\) on \((X/1000,X]\), separately in the classes
\(2\) and \(4\) modulo six. For ordinary ordered prime pairs the lower
bound is \(\gg X^2/\log^2 X\). Montgomery and Vaughan obtained these
orders on a sequence of sharp endpoints. We localize their norm
comparison by removing the unwanted output frequencies in \(L^1\).
The lower bounds persist when, on each interval of a partition with
interval lengths at least \(X\exp(-(\log X)^{1/3})\), the singular
series \(\mathfrak S(k)\) in the prediction is replaced by
\(a\,\mathfrak S(k)+b\), with constants \(a,b\) fitted from the data
on that interval.
\end{abstract}
Use ordered representations. Put \(L=\log X\), \(\eta=1/1000\),
and let \(\mathfrak S(k)\) be the usual binary singular series.
Consider either the log-weighted prime count or the ordinary count,
with their respective predictions:
\[
 \begin{array}{ll}
 R(k)=\sum_{p+p'=k}\log p\log p', & H(k)=(k-1)\mathfrak S(k),\\[2pt]
 R(k)=\#\{(p,p'):p+p'=k\},&
 H(k)=\mathfrak S(k)\displaystyle\sum_{2\le j\le k-2}
                      \frac1{\log j\log(k-j)} .
 \end{array}
\]
Write \(K_X= X L\) for the first convention and \(K_X=X/L\)
for the second.
\begin{theorem}
Unconditionally, for each \(h=2,4\bmod6\),
\[
 \liminf_{X\to\infty}\frac1{K_X^2}
       \inf_{\tau\in\mathbb R}
       \sum_{\substack{\eta X<k\le X\\ k\equiv h\ (6)}}
              |R(k)-\tau H(k)|^2\ \ge\ 10^{-5}.                      \tag{1}
\]
The two amplitudes may be chosen separately. The weighted result
also holds for von Mangoldt weights and for \(k\mathfrak S(k)\).
In particular the lower order on the full sharp prefix holds for
every sufficiently large endpoint \(X\). Every interval \((X/1000,X]\)
contains, in each of these two classes, an even integer with an
absolute error \(\gg\sqrt X\log X\), or \(\gg\sqrt X/\log X\)
in ordinary unit counts.
\end{theorem}
\href{https://personal.science.psu.edu/rcv4/personal/Publications/24-1-207.pdf}
{Montgomery--Vaughan (1973), Theorem 2 and Corollaries 1--3},
already gave the same squared-error orders under exponential weighting
and along a subsequence of sharp endpoints, and their Corollary~2 gives
the pointwise sizes \(\sqrt n\log n\) and \(\sqrt n/\log n\) along a
sequence. Their uniform sharp lower bounds (13)--(14) lose two powers
of the logarithm. We have not found the every-endpoint bound at full
order, or its localization to \((X/1000,X]\), in the sources we checked.
A related loss occurs in the Erd\H{o}s--Fuchs problem: Montgomery and
Vaughan (1990, Corollary~2) prove a localized every-\(N\) bound only
with a logarithmic loss and ask for a proof without it.
The argument below uses the norm comparison of Montgomery and Vaughan
(1973) at a finite polynomial.
There it bounds the mean square over all outputs of the truncated
convolution, up to \(2X\); compare the finite form of their argument
described by Chou, Haag, Huryn and Ledoan~\cite{chhl}. The step added here
removes the outputs above \(X\), and below \(\eta X\), in \(L^1\). The output interval and both residue
classes in (1) refer to the ordinary unrestricted count.
No sign for the individual errors follows.

\section{Squared prime polynomials in the two residue classes}
Fix \(r=1\) or \(2\bmod3\), so \(2r\bmod3\) identifies the desired
even class. On \([1,X]\) let \(A_j=(\log j)\mathbf1_{\PP}(j)\),
\(w_j=1\). For unit counts use \(A_j=L\mathbf1_{\PP}(j)\),
\(w_j=L/\log j\) for \(j\ge2\), \(w_1=0\). Then both count and
model are multiplied by \(L^2\), returning the common scale \(XL\).
Restrict both polynomials to \(j\equiv r\bmod3\), writing
\[
       P(x)=\sum_{j\equiv r} A_j e(jx),\qquad
       I(x)=\sum_{j\equiv r} w_j e(jx),\qquad e(x)=e^{2\pi ix}.
\]
Put \(Y=\sqrt X L^4\), and set
\[
 W(x)=\frac94\sum_{\substack{q\le Y\\3\nmid q}}
       \frac{\mu^2(q)}{\varphi(q)^2}\sum_{a(q)}^* I(x-a/q)^2,\qquad
                        T=P^2-\tau W.
\]
For \(k\equiv2r\bmod3\), the only other prime pairs use the prime 3.
Including prime powers would allow powers of 3 in these extra
pairs. The contribution is \(O(L^2)\) per output for either prime
convention as scaled here, including at odd outputs from the prime 2.
At other residues both polynomials \(P^2,W\) have zero coefficient.

On \(k\equiv2r\bmod3\) the full series with \(3\nmid q\) is
\((4/3)\mathfrak S(k)\) by the Euler factor at 3. Its tail after
\(Y\) is bounded pointwise by the positive divisor tail used in
\href{https://personal.science.psu.edu/rcv4/571s25/montgomery-vaughanII.pdf}
{Montgomery--Vaughan, Lemma 18.6}, regardless of the restriction
on \(q\). Its squared sum over \(k\le2X\) is \(\ll XY^{-2}L^3\).
The coefficients of \(I^2\) are bounded by \(\sum w_j^2\ll X\).
For \(k\le X\) in this residue class, summing \(w_jw_{k-j}\)
over \(j\equiv r\bmod3\) gives one third of its unrestricted sum
with error \(O(L^2)\), by partial summation. Indeed the nonnegative
weights \(w_j\) have supremum and total variation \(O(L)\) on the
integer interval, so their reflected product has total variation
\(O(L^2)\). The residue density, Euler factor and \(9/4\) multiply
to one. The full series has size \(O(X^{o(1)})\). Consequently
the squared-root error between the coefficients of \(T\) up to
\(X\) and the indicated true discrepancies is \(o(XL)\) for bounded
\(\tau\), including the odd outputs whose prediction is zero.

It is sufficient to work along sequences with bounded normalized
square error in (1), and then \(\tau=1+o(1)\).
In fact the PNT in the two fixed progressions gives the same first
mean for the count and prediction on \((\eta X,X]\). On scaled
counts their sums over the desired even class are each
\((1-\eta^2)X^2/8+o(X^2)\). For the prediction the mean of
\(\mathfrak S(k)\mathbf1_{k\equiv 2r\ (3)}\) is \(1/4\), by its
even Euler product, or the positive divisor expansion and summation
in the progression. The unit-count archimedean factor after scaling
is \(k+o(X)\) uniformly, by \(\sum_{j\le X}(w_j-1)^2=o(X)\).
For the observed first mean use the product PNT on the triangle
\(\eta<u+v\le1\) with the two primes in class \(r\).
Cauchy bounds the error in this comparison by \(O(X^{3/2}L)\).

\section{Removing large output frequencies in first absolute mean}
The sum \(A_3(Y)=\sum_{q\le Y,3\nmid q}\mu^2(q)/\varphi(q)\)
is \(\frac23\log Y+O(1)\), by the Euler factor or by subtracting
the terms divisible by 3 from the ordinary first mean. For fixed
\(s\ge0\), damp each frequency \(k\) of \(T\) by \(e^{-sk/X}\),
writing \(T_s\) for the result. Damping each input polynomial by
the same radial factor gives the damped squares exactly.
Write \(B_s=\int_0^1e^{-2su}du\). The PNT in class \(r\), Parseval,
and the triangle inequality give
\[
 \limsup\frac{\|T\|_1}{XL}\le\frac34,\qquad
 \liminf\frac{\|T_s\|_1}{XL}\ge \frac12 B_s-\frac14 B_s=\frac14 B_s .
                                                                        \tag{2}
\]
The model contribution is bounded by
\(\frac94 A_3(Y)\sum_{j\equiv r} w_j^2 e^{-2sj/X}\).
Its leading coefficient is \(1/4\). These estimates hold with
\(\tau=1+o(1)\). Restricting both input polynomials to \(j\le dX\)
for fixed \(0<d<1\), with \(Y,L,\tau\) as before, gives the
first upper estimate \(3d/4+o(1)\) on the original scale.

For real \(u\), let \(g=0\) up to \(1/2\), \(g=2u-1\) on
\([1/2,1]\), and \(g=1\) thereafter. The coefficient multiplier
\(h(u)=e^{-su}g(u)\) acting at \(u=k/X\) has \(L^1(\TT)\)
operator norm at most
\[
 \|\widehat h\|_1\le
 \sqrt{\pi}\,(\|h\|_2^2+\|h'\|_2^2/(4\pi^2))^{1/2}
 \le C_s:=\sqrt{\pi/(2s)}e^{-s/2}
                \sqrt{1+(s+2)^2/(4\pi^2)}.                            \tag{3}
\]
This follows by Fourier inversion, averaging translated copies
of the polynomial, and Cauchy--Schwarz on the real Fourier variable.
Only \(s>0\) is used in (3). Removing this part of \(T_s\)
leaves the multiplier \(e^{-su}(1-g(u))\) supported, on the
available nonnegative frequencies, in \([0,1]\).

To also remove \(u\le\eta\) use
\(v_\eta(u)=2(1-|u|/(2\eta))_+-(1-|u|/\eta)_+\).
It equals 1 through \(\eta\), vanishes from \(2\eta\) onwards,
and lies in \([0,1]\). Its multiplier norm is at most three since
each tent has a nonnegative real Fourier transform of integral one.
On its support \(g=0\), and the coefficients up to \(2\eta X\)
are exactly those of the polynomial formed by restricting both
input slots to \(j\le2\eta X\). Radial damping is an \(L^1\)
contraction for analytic polynomials by the Poisson kernel.
Thus the removed small-end contribution has norm at most
\((9\eta/2+o(1))XL\). The remaining multiplier has modulus at
most one and support \(\eta X<k\le X\). From (2)--(3) its output
has \(L^1\) norm, divided by \(XL\), at least
\[
             B_{12}/4-\tfrac34 C_{12}-9/2000-o(1)
                                      >0.004-o(1).
\]
The \(L^2\) norm is larger. Returning from the truncated model and
discarding odd outputs costs \(o(XL)\), proving (1). Omitting or
inserting proper prime powers in the two unrestricted slots changes
the full squared-output polynomial in \(L^2\) by
\(O(\sqrt X)\,O(\sqrt{XL})=o(XL)\).
Indeed Chebyshev's bound gives \(\sum_{p^j\le X,\ j\ge2}\log p\ll\sqrt X\),
which bounds the supremum norm of the difference of the two input
polynomials. Their sum has \(L^2\) norm \(O(\sqrt{XL})\) by Parseval.
Replacing \(k-1\) by \(k\) costs \(X^{1/2+o(1)}\).
\section{A fitted local mean and singular-series amplitude}
The same constant \(10^{-5}\) in (1) survives the following larger
fit. Write \(H_0(k)=H(k)/\mathfrak S(k)\) on the chosen even class.
Choose \emph{any} partition of \((\eta X,X]\) into intervals, each
of length at least \(X\exp(-(\log X)^{1/3})\). In each interval
\(B\) fit two arbitrary constants, replacing the prediction by
\[
             (a_B\mathfrak S(k)+b_B)H_0(k).
\]
The partition and constants can depend on the observed counts.
Thus arbitrarily many fitted local main terms are permitted at
the indicated resolution. We give details since a small relative
change in the main need not be small in squared error.
Montgomery and Vaughan (1973, p.~209) already raised further main terms
and judged an essential improvement unlikely; Vaughan (1972, Theorem~2)
proves a \(\limsup\) version, with finitely many power-type main terms,
for representation functions of general sequences.

Use the scaled coefficient convention from the proof, so \(H_0\)
is of order \(X\) on this interval. Write \(K=\exp(L^{1/3})\).
The first-mean comparisons over any subinterval \(B\), refined to
either of the classes \(k\equiv0,1\bmod5\) as well as the chosen
class modulo six, are
\[
 \begin{split}
 \sum_{k\in B,c(30)} R(k)/H_0(k)&=\mu_c\,|B|/30+
                                      O_\eta(Xe^{-c_0\sqrt L}),\\
 \sum_{k\in B,c(30)}\mathfrak S(k)&=\mu_c\,|B|/30+O(X^{o(1)}).
 \end{split}                                                        \tag{4}
\]
Here \(\mu_c=15/8\) or \(45/32\) according as \(k=0\) or \(1\bmod5\).
For the second line use the positive divisor expansion at odd primes
on each even class. The local factor at 5 has the two values \(5/4\)
and \(15/16\), multiplying the common conditional mean \(3/2\)
on \(k\equiv h\bmod6\). The total floor error in summing the divisor
weights through \(X\) is \(X^{o(1)}\); the mean tail beyond \(X\)
contributes \(X^{o(1)}\) as well by the divisor bound.

For the first line, in each fixed unit class modulo 30 replace the
prime weights in each input slot by \(30/\varphi(30)\) times the
weights on the integers in that class. The PNT in these fixed
progressions, also after partial summation for unit counts, gives
prefix error \(O(X\exp(-2c_0\sqrt L))\) for sufficiently small
\(c_0>0\). In a two-slot triangular prefix \(m+n\le t\), apply
this first in the inner variable, then to the other variable
against a monotone partial sum. The resulting error is
\(O(X^2\exp(-2c_0\sqrt L))\). The normalized weight \(X/H_0(k)\)
has supremum \(O_\eta(1)\) and total variation \(O_\eta(L^2)\).
Indeed each first difference of the integer two-slot convolution
is \(O(L^2)\) by the variation and supremum of one-slot weights.
Partial summation therefore gives the first stated error. The
integer comparison at each \(k\) has one thirtieth of the input
weight per permissible class with error \(O(L^2)\). There are
four or three permissible input classes, respectively. This gives
the same \(\mu_c\), and the finitely many excluded small primes are
harmless.

Suppose the normalized fitted error stays bounded along a sequence.
Testing the discrepancies on either subprogression in \(B\) after
division by \(H_0(k)\) costs \(O(\sqrt{|B|}\,L)\) by Cauchy.
Equations (4) give two linear equations in \(a_B,b_B\), whose
coefficient rows after normalization are
\((\mu_c+O(X^{o(1)}/|B|),1+O(1/|B|))\). Their limiting matrix
is nonsingular. The right-hand sides are
\(\mu_c+O_\eta(K e^{-c_0\sqrt L}+L\sqrt{K/X})\).
Consequently \(\max_B(|a_B-1|+|b_B|)=O_\eta(e^{-c_1\sqrt L})\)
with fixed \(c_1>0\).

Projection of a trigonometrical polynomial onto one interval
of integer frequencies has \(L^1\) operator norm \(O(L)\) up
to degree \(2X\), by the Dirichlet kernel. Projection onto the
chosen fixed congruence class is a contraction by finite character
averaging. The original model has \(\|W\|_1\ll XL\). The integer
prediction \(H_0(k)\) before the residue projection is furnished
by the square of the full integer polynomial, of \(L^1\) norm
\(O(X)\). The total \(L^1\) cost of these fitted corrections in
the truncated model is therefore \(O(KL e^{-c_1\sqrt L}XL)=o(XL)\).
The localized multiplier in the proof has bounded \(L^1\) norm:
on analytic polynomials use the Poisson contraction, (3), and
the low-frequency tents. The full-series coefficient approximation
still costs \(o(XL)\) in \(L^2\), since the intervals are disjoint
and the amplitudes bounded. Hence the preceding lower bound survives.

\end{document}